\documentclass[11pt,a4paper]{article}

\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=239mm,headheight=14pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,tikz,booktabs,fancyhdr}
\definecolor{ink}{HTML}{162F48}
\definecolor{pine}{HTML}{006A69}
\definecolor{clay}{HTML}{AA4425}
\definecolor{indigo}{HTML}{485AB4}
\definecolor{faint}{HTML}{DAE3E9}
\usepackage[unicode,colorlinks,linkcolor=pine,citecolor=pine,urlcolor=pine]{hyperref}
\hypersetup{pdfauthor={Yusuke Watanabe},pdftitle={First-Sweep Phase Selection in Belief Propagation},
 pdfsubject={Convergence to Bethe minima and a Gaussian transition on cubic graph covers}}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\ps}{p_\star}
\newcommand{\zs}{z_{\rm s}}
\newcommand{\Ls}{L_{\rm s}}
\DeclareMathOperator{\av}{avg}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Zinit}{\textsf{Z}}
\newcommand{\Uinit}{\textsf{U}}
\newcommand{\arct}{\operatorname{atanh}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\sgn}{sign}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}First-Sweep Phase Selection in Belief Propagation\par}
\vspace{3mm}
{\large Yusuke Watanabe}
\end{center}
\begin{abstract}
How much can the order of the first sweep affect the final answer of
belief propagation? We construct ferromagnetic Ising models on cubic
graphs where one order selects the same suboptimal fixed point on every
one of a subexponential number of random restarts. Another order selects
the unique global Bethe minimum from the first sample. Both conclusions
hold simultaneously with exponentially high probability. On $N=4n$
vertices each schedule updates every directed message once, with $3n$
updates in the first batch and $9n$ in the second. Both runs then use
the same parallel iteration. The two points have Jacobian spectral radii
below $0.49$, and their free energies differ by a positive constant per vertex.
On typical lifts of the complete graph on four vertices we vary the fraction
of local choices favoring one schedule. Conditional on the graph, the final
selection probability has a Gaussian transition of width $N^{-1/2}$.
Fixing the count removes its binomial contribution to the variance.
Even with deterministic neutral initialization, a third-order interaction
among the selected locations leaves a strictly positive variance.
For small field contrast of order $e$ and sufficiently small positive
bias, the width in units of $n^{-1/2}$ has order $e^{-1}$ with uniform
random initial messages, order one with neutral messages and independent
choices, and order $e^2$ with neutral messages and a fixed count.
We compare these scales on graphs with up to $1\,048\,576$ vertices.
\end{abstract}

\section{Introduction}

Suppose that a parallel belief propagation (BP) implementation has
settled on the same solution after many independent restarts. Its local
linearization predicts rapid convergence, and no restart has found a
solution of lower Bethe free energy. What evidence does this give that
the selected fixed point minimizes the Bethe objective?

We give an example in which all of these observations hold and the
loss is proportional to the number of vertices. Moreover, an alternative
run starting from the very same messages reaches the global minimum.
The only change is which of two incoming messages is updated early
at each of a set of vertices in the first sweep. Both runs then execute
the same parallel BP iteration indefinitely.

The example uses a finite-temperature binary Ising model on lifts of
$K_4$. Every vertex has degree three and every interaction has the same
positive strength. Small fields of opposing signs distinguish two types
of vertices, while a common positive bias breaks the symmetry between
the two phases. Each early update decides which of these opposing fields
gets an extra step of propagation. We ask how often the better phase
is selected and how sharply that probability changes.

\begin{itemize}
\item \textbf{A separation at fixed cost.}
For one order, even a subexponential number of random restarts
concentrates on a single inferior fixed point. Reversing the local
choices selects the unique global Bethe minimum with exponentially
high probability (Theorem~\ref{thm:A} and Corollary~\ref{cor:restart}).
The Jacobian spectral radii at both points are below $0.49$.
Ordinary parallel BP from the start also succeeds in this example.
The result concerns a loss caused by the first sweep.
\item \textbf{A transition in the order of updates.}
Mixing the two choices across vertices produces a threshold.
On its $N^{-1/2}$ scale the limiting success probability is a normal
distribution function, conditional on the graph (Theorem~\ref{thm:B}).
Fixing the number of choices of each kind removes precisely one
component of the variance. Even if every initial message is neutral,
randomness in the locations leaves a strictly positive variance.
\item \textbf{Three scales for the width.}
At small fields the response to the fraction of early choices scales
linearly with the field contrast. With neutral messages the leading
fluctuation comes from the count. Fixing it leaves a standard deviation
of cubic order in the contrast. Dividing by the response gives a width
of quadratic order, in units of the inverse square root of the number
of choices (Corollary~\ref{cor:widths}).
\end{itemize}

The distinction between the basin of a fixed point and the probability
of reaching it is essential. Let $T$ be the common parallel update,
$\mathcal B_+$ its basin of the optimal point, $S$ a first sweep, and
$\mu$ the initialization law. For a deterministic sweep the probability
in question is $\mu(S^{-1}\mathcal B_+)$. The set $\mathcal B_+$ is
identical in the two experiments. Our comparison changes the distribution
that enters it. We restrict the sweep to two batches of prescribed sizes,
each message being updated exactly once. An arbitrary new initialization
would give little information about what an implementation can do in
one pass.

One might expect the fraction of early updates of each type to
determine the outcome once the initial messages are fixed. On a
56-vertex example in Section~\ref{sec:data}, exactly six of the
fourteen choices favor the positive phase. Of the $3\,003$ ways to
place them, numerical enumeration gives eight negative outcomes.
Moving one choice changes such an outcome to a positive one.
Theorem~\ref{thm:B} shows how sensitivity to placement can survive
at arbitrarily large sizes.

\subsection{Related work}\label{sec:related}

\paragraph{Bethe values, attraction and repeated runs.}
The variational description of BP links fixed points to stationary
beliefs \cite{YFW}. Heskes \cite[Sections 4--5]{Hes} studied the relation
between stable fixed points and local minima, and Watanabe and Fukumizu
\cite{WF} related the Bethe Hessian to a nonbacktracking operator.
A local test can also certify a whole neighborhood. Leisenberger
et al.\ \cite[Theorem 1]{LKSP} use a quadratic Lyapunov function to
obtain inner estimates of attraction regions. We give a radius uniform
in graph size in a normalized Euclidean norm. This lets us use local
information about a typical message even when the largest message error
remains appreciable.

An exponentially small basin for a phase of lower free energy has an
important precedent in the stochastic block model. Decelle et al.\
\cite[discussion following Fig.~2]{DKMZ} describe this scenario in
the hard phase. Zhang, Moore and Newman \cite{ZMN}
discuss the global optimum and compare random and informative
initializations in networks with unequal groups. Moore
\cite[Sec.~9]{Moore} discusses the implications for repeated runs.
Our exponential bounds are for a specified product law on a fixed
Ising graph. They do not settle a computational hardness conjecture
for community detection.

The frequency with which BP finds a solution is itself an empirical
observable. Knoll and Pernkopf \cite[Sec.~4.1.1 and Fig.~2]{KP}
compare frequency ratios with Bethe partition-function ratios on grids.
Perugini and Ricci-Tersenghi \cite[Secs.~V--VI]{PRT} use previously
found states to guide a search in the zero-temperature random-field
Ising model. Knoll, Weller and Pernkopf \cite[Eq.~(16)]{KWP}
follow solutions while increasing the interactions.
Here the coupling, fields and initial sample can all be held fixed.

\paragraph{What update schedules can change.}
Under a sup-norm contraction and bounded update gaps, asynchronous
iteration has the same unique limit \cite[Theorem 3.2]{EMK}.
Residual BP \cite{EMK} prioritizes changes in messages in
order to accelerate inference. Sutton and McCallum \cite{SM} compare
update counts and marginal errors for dynamic schedules. Knoll
et al.\ \cite[Fig.~2]{KRTP} include a four-vertex complete graph in
their comparison of convergence and iteration counts. Aksenov,
Alistarh and Korhonen \cite[Lemma 2]{AAK} analyze the work of relaxed
residual scheduling on a tree with one initial source of residuals.
Bassi, Posluns and Jeffrey \cite{BPJ} study parallel priority scheduling.
In our setting, the two schedules agree from the second sweep on,
and the observable is the limiting fixed point.

There are particularly instructive parallels in coding. Sharon,
Litsyn and Goldberger \cite[Sec.~IV]{SLG} derive density evolution for
serial schedules and a concentration result for the number of erroneous
messages at a specified iteration. Vila Casado, Griot and Wesel
\cite[p.~3]{VGW} compare success and failure on the same noise sample
for different decoding schedules. Conversely, in the erasure recursion
of Kudekar, Richardson and Urbanke \cite[Definition 13 and Lemma 14]{KRU},
admissible schedules from the all-erasure state lead to the same fixed
point. Our two-sided fields and initializations allow a choice of phase.
The time horizon for declaring success is unbounded.

\paragraph{The role of the field and the graph.}
Dembo and Montanari \cite[Theorem 2.6]{DMIsing} prove convergence with
a positive uniform field and positively biased starts. For nonnegative
fields and interactions, Koehler \cite[Lemma 3.3 and Theorem 3.4]{Koe}
connects the maximal fixed point reached from the all-plus start to the
global Bethe optimum. The multiregular model of Alberici et al.\
\cite[Theorems 2.5 and 2.8]{ACMZ} includes a typed cavity recursion,
with results for positive fields and for arbitrary fields at high
temperature. We use mixed fields at a coupling for which the zero-field
linear growth factor is $2r=1.36$. Our construction is compatible with
the positive-field and uniqueness results. The global comparison here
uses the submodularity of the optimized ferromagnetic edge cost
\cite{WJ} across each matching of the lift.

\paragraph{Critical windows and the growth of an initial fluctuation.}
A normal transition on the inverse square root scale occurs in
finite-length decoding \cite[Lemma 3.1]{AMRU} and in the appearance
of a random hypergraph core \cite[Theorem 2.3]{DMcore}.
The varying quantities there are a channel parameter and a hypergraph
density. Here the instance is frozen before we randomize the first
sweep. In a different direction, spectral amplification from random
initialization appears in BP for graph coloring \cite[Theorem 1.1]{CMV}
and in approximate message passing for dense synchronization
\cite[Theorem 1]{LFW}. Our sparse recursion has dependent inputs once
the computation paths encounter cycles. We control their effect up
to logarithmic depth and identify the fluctuation that decides the
infinite-time outcome.

\subsection{Proof strategy}
The variational and dynamical arguments use the lift in different
ways. Sorting the magnetizations in each fiber reduces global
minimization to the base. A spectral estimate and a truncation argument
then separate a single unstable coordinate from a decaying remainder
on the full lift (Section~\ref{sec:geom}). The covering tree determines
the threshold through a monotone comparison of message laws
(Section~\ref{sec:tree}).

At the threshold, the fluctuation deciding the phase is too small
at fixed time for an exit test. Section~\ref{sec:fluct} propagates it
to time $\lceil\log_2 n\rceil$ while controlling the bias due to
overlapping inputs. Section~\ref{sec:selection} identifies a component
orthogonal to the number of favorable updates, and passes from a
binomial count to a prescribed count. Section~\ref{sec:widths}
compares the widths by bounding the variance left after this
conditioning. Section~\ref{sec:data} reports
finite-size experiments and a small example in which moving a single
favorable choice changes the outcome. Appendix~\ref{sec:certificate}
certifies the Bethe optimum and stability for the experimental fields.

\section{Two sweeps and the selection theorems}\label{sec:results}

\subsection{Model and success event}
Let $G$ be an $n$-sheeted lift of $K_4$, with types $A,B,C,D$ and
$N=4n$ vertices. Each pair of distinct types is joined by a perfect
matching. The law of the spins $S_i\in\{-1,1\}$ is proportional to
\[
 \exp\left(J\sum_{ij\in E(G)}S_i S_j+\sum_i h_i S_i\right),
 \quad r=\tanh J=17/25,\quad
 (h_A,h_B,h_C,h_D)=(e+b,-e+b,b,b).
\]
We fix $e>0$ sufficiently small and then $b>0$ sufficiently small
depending on $e$. In particular $b<e$. Neither varies with $n$.
The model has a uniform ferromagnetic coupling and fields of both signs.
The choice of $r$ separates two rates. At zero field the constant
mode grows by $2r>1$ at the origin, while the largest standard deviation
across message types on the tree falls by a factor of at most
$\sqrt{2}r<1$ per iteration. We chose $17/25$ inside
$(1/2,1/\sqrt{2})$ to give rational outer message magnetizations
$\pm3/5$, a linear contraction factor $8/17$ there, and room for the
spectral and time-scale bounds in Sections~\ref{sec:geom} and~\ref{sec:fluct}.
The numerical bounds below are for this choice of $r$.

A directed message $\mu_{i\to j}$ is a probability vector on the receiving
spin. Its half log odds and message magnetization are
\[
 x_{i\to j}=\tfrac12\log\big(\mu_{i\to j}(+)/\mu_{i\to j}(-)\big),
 \qquad m_{i\to j}=\tanh x_{i\to j}.
\]
With the nonbacktracking input matrix $B$, the parallel sum-product map is
\begin{equation}\label{eq:T}
 (Tx)_{i\to j}= f(h_i+(Bx)_{i\to j}),\quad
 (Bx)_{i\to j}=\sum_{k\sim i,\,k\ne j}x_{k\to i},\quad
 f(u)=\arct(r\tanh u).
\end{equation}
Under $\Uinit$ the $\mu_{i\to j}(+)$ are independent uniform variables
on $(0,1)$. Under $\Zinit$ they all equal $1/2$. Only the initial messages
in $\Uinit$ have unbounded log odds. In either case all entries lie in
$[-J,J]$ after one sweep.

For locally consistent vertex and edge laws $q_i,q_{ij}$, write
$\mathcal H(q)=-\sum q\log q$ and set
\begin{equation}\label{eq:FB}
 F_B(q)=-\sum_i h_i\E_{q_i}S_i-J\sum_{ij\in E(G)}\E_{q_{ij}}S_i S_j
        -\sum_{ij\in E(G)}\mathcal H(q_{ij})+2\sum_i\mathcal H(q_i).
\end{equation}
Success means convergence of the messages to the fixed point whose beliefs
globally minimize \eqref{eq:FB}. We study this variational objective
without assuming that it ranks errors in the true marginals.

\subsection{A binary choice at each vertex of type C}
Label each such vertex $c$ with a mark $I_c\in\{0,1\}$. Denote its neighbors
by $a,b',d$ in types $A,B,D$, respectively. The first sweep consists of
the following two parallel batches.
\begin{enumerate}
\item At every $c$, update $c\to a$ and $c\to b'$. In the same batch
update $a\to c$ if $I_c=1$, or $b'\to c$ if $I_c=0$.
\item Update all remaining messages from the state after the first batch.
\end{enumerate}
Thus the two batches contain $3n$ and $9n$ updates.
Write $x_1$ for the resulting state. For all $t\ge1$ use $x_{t+1}=Tx_t$.
Let $\mathcal S_+$ and $\mathcal S_-$ denote convergence to the two
points $z_+$ and $z_-$ specified below.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,thick]
\foreach \offset/\i/\choice in {0/1/A,7.25/0/B}{
 \begin{scope}[shift={(\offset,0)}]
 \node[font=\small\bfseries,text=ink] at (2.8,1.55) {$I_c=\i$\quad \choice\ first};
 \coordinate (A) at (0.55,.77);
 \coordinate (B) at (0.55,-.77);
 \coordinate (C) at (2.8,0);
 \coordinate (D) at (5.05,0);
 \draw[->,pine,shorten >=8pt,shorten <=8pt] (C) to[bend right=13] (A);
 \draw[->,pine,shorten >=8pt,shorten <=8pt] (C) to[bend left=13] (B);
 \ifnum\i=1
 \draw[->,pine,shorten >=8pt,shorten <=8pt] (A) to[bend right=12] (C);
 \draw[->,gray,dashed,shorten >=8pt,shorten <=8pt] (B) to[bend left=12] (C);
 \else
 \draw[->,gray,dashed,shorten >=8pt,shorten <=8pt] (A) to[bend right=12] (C);
 \draw[->,pine,shorten >=8pt,shorten <=8pt] (B) to[bend left=12] (C);
 \fi
 \draw[->,clay,line width=1.5pt,shorten >=9pt,shorten <=9pt] (C)--(D)
   node[midway,above,font=\footnotesize] {batch 2};
 \foreach \v in {A,B,C,D}{\node[circle,draw=ink,fill=white,inner sep=2.2pt,
    text=ink,font=\small] at (\v) {\v};}
 \end{scope}}
\end{tikzpicture}
\caption{Local choice in the first sweep. Green arrows are updated in batch 1.
The orange output reads one fresh and one old input, the latter indicated
by a dashed arrow. The omitted $D\to C$ is updated in batch 2 in both cases.}
\label{fig:sweep}
\end{figure}

For a fixed initialization, changing $I_c$ changes at most the output
$x_1^{c\to d}$. Indeed, the two arrows into $c$ from $A,B$ exclude
inputs from $c$ and see only old values from their other neighbors,
whichever batch they are in. Since $c\to a$ and $c\to b'$ have
already been updated in batch 1, only $c\to d$ can use the fresh
input in batch 2. This isolates the effect of the choice on one arc.

A vertex-by-vertex Gauss--Seidel sweep can create the same local
asymmetry. For example, update all outgoing messages of each vertex
in type order $A,C,B,D$ or $B,C,A,D$. At $C$ the fresh input changes
sides. Other messages also change under these orders, so the isolation
property and our selection theorems need not carry over.

We use two random designs independent of the initialization. In the
\emph{Bernoulli design} the marks are independent with probability $p$
of being one. In the \emph{fixed-count design} the set of ones is uniform
among the $k$-subsets of the $n$ positions.

\subsection{Results conditional on the graph}
We use two conditions on a deterministic sequence of lifts with
$n\to\infty$.
\begin{itemize}
\item[(G1)] The adjacency operator on the orthogonal complement of constants
has norm at most $a=2.8285$.
\item[(G2)] For each fixed radius the fraction of vertices with a cycle in
their ball tends to zero.
\end{itemize}
All probabilities below are conditional on the graph. We use
$\exp(-\Omega(N))$ for an upper bound $e^{-cN}$ with $c>0$ independent
of the size, for all sufficiently large $N$. The constant may depend on
the fields and on the limiting value of the control parameter.

\begin{mainthm}[First-sweep selection]\label{thm:A}
Fix $e>0$ sufficiently small and then $b>0$ sufficiently small
depending on $e$. On every finite lift the parallel map has fixed
points $z_\pm$, lifted from $K_4$, with strictly positive and strictly
negative half log odds, respectively. Their Jacobian spectral radii
are less than $0.49$.
The beliefs at $z_+$ uniquely minimize $F_B$, and
$F_B(z_-)-F_B(z_+)=\Delta N$ for some $\Delta>0$ independent of $N$.
Parallel BP from time zero under $\Zinit$ converges to $z_+$ on every
finite lift.

Under (G1) each point attracts a ball of positive radius independent of
size in the root mean square (RMS) norm on half log odds.

Assume (G1)--(G2) for the following probabilistic statements.
For each of $\Uinit$ and $\Zinit$ there is a graph-independent threshold
$0<\ps<1/2$. If the Bernoulli parameters tend to $p$, or $k/n\to p$,
then
\[
 \begin{array}{ll}
  \PP(\mathcal S_-)\ge 1-\exp(-\Omega(N)) & (p<\ps),\\
  \PP(\mathcal S_+)\ge 1-\exp(-\Omega(N)) & (p>\ps).
 \end{array}
\]
Parallel BP from time zero under $\Uinit$ selects $z_+$ with probability
at least $1-\exp(-\Omega(N))$.
\end{mainthm}

\begin{cor}[Restarts versus changing the order]\label{cor:restart}
Under (G1)--(G2) and the field assumptions of Theorem~\ref{thm:A},
use $\Uinit$. With $B$ first everywhere the success probability lies
between $e^{-CN}$ and $e^{-cN}$ for some $C,c>0$. Take any $R_N\ge1$
with $\log R_N=o(N)$ and any coupling of $R_N$ such initializations.
With probability at least $1-\exp(-\Omega(N))$, all $R_N$ runs with $B$
first converge to $z_-$ and a run reusing the first initialization with
$A$ first converges to $z_+$.
\end{cor}

For the window we add (G3), the two-path overlap bound
\eqref{eq:overlap} below. It controls the bias due to cycles on the scale
of the critical fluctuations. Define $v_0=\ps(1-\ps)$ and let $\Phi$ be
the standard normal distribution function.

\begin{mainthm}[Gaussian window]\label{thm:B}
Assume (G1)--(G3). Fix $e>0$ sufficiently small and then $b>0$
sufficiently small depending on $e$. For each initialization law
there are constants
$\chi>0$ and $\sigma^2>v_0\chi^2$ depending only on the model and the
initialization, with the following limits for every $s\in\R$.
\begin{align}
 \sqrt n\,(p_n-\ps)\to s
 &\quad\Longrightarrow\quad
 \PP(\mathcal S_+)\longrightarrow\Phi(\chi s/\sigma)
 &&\text{(Bernoulli)},\label{eq:bern}\\
 (k_n-n\ps)/\sqrt n\to s
 &\quad\Longrightarrow\quad
 \PP(\mathcal S_+)\longrightarrow
 \Phi\left(\frac{\chi s}{\sqrt{\sigma^2-v_0\chi^2}}\right)
 &&\text{(fixed count)}.\label{eq:fixed}
\end{align}
In each case the probability of $\mathcal S_-$ tends to the complementary
limit.
\end{mainthm}

By Proposition~\ref{prop:lifts}, Theorems~\ref{thm:A} and~\ref{thm:B}
and Corollary~\ref{cor:restart} hold along every sequence chosen from
sets of uniform random lifts of probability $1-o(1)$.
The exponential bounds concern the randomness remaining after the graph
is fixed.

The normalizations use the number $n=N/4$ of choices. Under $\Zinit$
with fixed count the locations are the only source of randomness.
The strict inequality for the variance is what makes
\eqref{eq:fixed} a genuine transition even in that case.
We make no assertion that every trajectory on every finite lift
converges, or that these two attractors exhaust all attracting points.

\paragraph{The size of the window.}
In the coordinate $s$ of Theorem~\ref{thm:B} the two curves are
$\Phi(s/w)$ and $\Phi(s/w_{\rm fix})$, where
\begin{equation}\label{eq:widths}
 w=\sigma/\chi,\qquad w_{\rm fix}^2=w^2-v_0 .
\end{equation}
The two initializations can have very different widths.

\begin{cor}[Small-field widths]\label{cor:widths}
For the limiting curves of Theorem~\ref{thm:B}, there are $e_0>0$
and $b_0(e)>0$ such that for $0<e<e_0$ and $0<b<b_0(e)$,
\[
 \begin{array}{c|cc}
  & w & w_{\rm fix}\\\hline
  \Uinit & \Theta(e^{-1}) & \Theta(e^{-1})\\
  \Zinit & \Theta(1) & \Theta(e^2)
 \end{array}
 \qquad\text{and}\qquad \chi\asymp e\quad\text{in both cases}.
\]
Here $\Theta$ and $\asymp$ mean upper and lower bounds by positive constant
multiples, uniform in this field range.
\end{cor}

The graph-size limit is taken first, with fixed fields. The comparison
describes how the constants of that limit vary with the fields.
Section~\ref{sec:widths} proves the corollary.

\paragraph{Why degree three?}
It is the smallest possible maximum degree for this effect in a finite
pairwise Ising model. With maximum degree two, each message in
\eqref{eq:T} uses at most one input. Even for unequal finite real
couplings the parallel map is then a sup-norm contraction with constant
at most $\max_{ij}|\tanh J_{ij}|<1$ if there is an edge. Any finite
initial sequence of updates followed by parallel BP has the same limit.

\section{Two strongly attracting phases and a saddle}\label{sec:geom}

We first locate the optimizer on the four-vertex base. We then give a
criterion on the lift for entering one of the two attracting regions.
The criterion uses an average norm because a small fraction of the messages
may still be far from their limiting values.

\subsection{The variational comparison}
At an interior stationary point of \eqref{eq:FB} the usual BP beliefs
have single-site field $h_i+\sum_{k\sim i}x_{k\to i}$ and edge law
proportional to
\[
 \exp(JS_i S_j+u_{i\to j}S_i+u_{j\to i}S_j),\qquad
 u_{i\to j}=h_i+(Bx)_{i\to j}.
\]
We recall the argument in order to track global optimality under lifting.
First, a minimizing vertex law cannot be deterministic. Give its missing
spin probability $\epsilon$ and replace its incident edge laws by products
with the unchanged neighbors. The energy changes by $O(\epsilon)$ and
the net entropy contribution to $F_B$ decreases by the binary entropy
of $\epsilon$. With positive marginals the optimum on an edge is
strictly positive by mixing with the product law.

Write $s_i=\E_{q_i}S_i$ for the vertex magnetization and
$H(s,t)$ for the minimum of the negative edge entropy minus the
coupling term at endpoint magnetizations $s,t$. Strict convexity gives
unique edge laws. In the interior,
\[
 H(s,t)=\sup_{u,v}\left\{us+vt-
 \log\sum_{\alpha,\beta=\pm1}\exp(J\alpha\beta+u\alpha+v\beta)\right\}.
\]
Thus the two first derivatives are the two edge fields.
Stationarity at vertex $i$ reads
$\sum_{j\sim i}u_{i\to j}=h_i+2\arct s_i$.
Marginalizing each edge gives
$\arct s_i=u_{i\to j}+f(u_{j\to i})$.
Together these equations give \eqref{eq:T} with
$x_{j\to i}=f(u_{j\to i})$, and conversely. In particular the recovery
of the messages from positive stationary beliefs is continuous.

\begin{lemma}\label{lem:sort}
For fields pulled back from the base, the minimum of $F_B$ on a lift
is $n$ times its minimum on the base. If the base minimizer is unique,
its pullback is the unique minimizer on the lift.
\end{lemma}
\begin{proof}
The Hessian of $H$ is the inverse of the covariance matrix of the two
spins. Positive $J$ makes the covariance strictly positive, as is also
seen from the odds ratio $\exp(4J)>1$. Hence $H_{12}<0$
(cf.\ \cite[Theorems 7--8]{WJ}). Integrating over a rectangle shows that
pairing two sorted lists of endpoint magnetizations in the same order
minimizes the sum of edge costs. Sort the magnetizations in each type.
Matching equal ranks on each of the six edge types can only reduce the
total cost and preserves the single-site terms. The resulting lower bound
is the sum of $n$ feasible base objectives. Pulling back any base minimizer
attains the bound. In case of uniqueness every rank must have the same
base magnetizations, and the optimal edge laws are unique.
\end{proof}

At zero field on the base,
$2H(s,t)\ge H(s,s)+H(t,t)$ with strict inequality for $s\ne t$.
By regularity, the objective is bounded below by the sum over vertices
of the homogeneous per-vertex objectives at their magnetizations.
Equality at the minimum forces a common magnetization and therefore
a constant message. The scalar iteration $g(x)=f(2x)$ has fixed points
$0,\pm x_0$ with $\tanh x_0=\sqrt{2r-1}=3/5$.
To compare their values, use the beliefs of the constant fixed point
$x$ in the field $h(x)=f^{-1}(x)-2x$. Their zero-field objective per
vertex has derivative $h(x)(\tanh(h(x)+3x))'$ by stationarity.
This is negative on $(0,x_0)$ since $g(x)>x$ there and $h(x)+3x$
is increasing. Thus exactly the two outer points minimize.

At these points $g'(\pm x_0)=(1-r)/r=8/17$. The implicit function
theorem gives two continuations $z_\pm$. For small fields there are
sup-norm boxes of fixed positive radius about both on which the row
sums of $DT$ are less than $0.49$. This remains true on every lift.
By compactness on the base, continuity of the objective, and continuous
recovery of messages, every global minimum at small fields lies on one
of the two branches. At $b=0$ spin reversal and exchange of $A,B$
give equal values. The derivative of the stationary value in $b$ is
minus the total magnetization. It favors $z_+$ strictly for small positive
$b$. Lemma~\ref{lem:sort} proves uniqueness and the extensive gap.

\subsection{Separating the expanding direction}
Write $\av$ for the linear functional averaging over the directed
edges. Use the norm $\norm{x}^2=\av(|x|^2)$ and its operator norm. Put
\[
 L=rB,\qquad \lambda=2r=1.36,\qquad \gamma=0.975.
\]
Both row and column sums of $B$ equal two. At either outer point
the norm of the derivative is below $0.49$ by entrywise domination by
a multiple of $B$.

\begin{lemma}\label{lem:linear}
Under (G1), uniformly in size,
\begin{equation}\label{eq:gap}
 \norm{L^j(I-\one\av)}\le C(0.970)^j.
\end{equation}
The zero fixed point at zero field continues on the base to $\zs$.
On every lift $\Ls=DT(\zs)$ has positive right and left eigenvectors
$v,l$ normalized by $\av(v)=lv=1$, with
\begin{equation}\label{eq:stable}
 1.359<\Lambda\le\lambda,\quad
 \Ls v=\Lambda v,\quad l\Ls=\Lambda l,\quad
 \norm{\Ls^j Q}\le C(0.972)^j,\qquad Q=I-vl.
\end{equation}
Here $v$ is constant on each directed type and $l$ acts on the twelve
type averages, so its individual coefficients are $O(1/n)$.
\end{lemma}
\begin{proof}
Let $Ou,Hu$ put a vertex function on the tail and head of a directed
edge. For an adjacency eigenvector with eigenvalue $a_i$,
$BOu=a_i Ou-Hu$ and $BHu=2Ou$.
For a nonconstant eigenvector of unit vertex RMS, the Gram matrix
of this pair has diagonal one and off-diagonal $a_i/3$. Its conditioning
is uniform by (G1). Different orthogonal eigenvectors give orthogonal
blocks. On the remaining orthogonal complement $B$ is minus reversal.
This is the nonbacktracking decomposition used, for instance, in
\cite[Proposition 3.1]{LP}. The roots of $z^2-a_i z+2=0$ have moduli
at most $(a+\sqrt{a^2-8})/2$, which multiplied by $r$ is strictly
below $0.970$. The divided difference for the $j$th power is bounded by
$j$ times the larger modulus to power $j-1$, including coinciding roots.
This proves \eqref{eq:gap}.

At zero field the simple eigenvalue $\lambda$ is the only one outside
the unit disk. In particular $I-L$ is invertible. Continue the central
fixed point and this eigenpair on the base. The eigenvector equations
lift by the matching property, and $f'\le r$ gives the upper bound on
$\Lambda$. The operator $\Ls Q$ approaches $L(I-\one\av)$ uniformly
in the lift. By \eqref{eq:gap} choose a fixed power $j$ with norm
strictly below $(0.972)^j$ at zero field. Continuity and division of
arbitrary powers into blocks give \eqref{eq:stable}.
\end{proof}

\subsection{Uniform control in root mean square}
The global comparison
\begin{equation}\label{eq:abs}
  |T^j x-T^j y|\le L^j|x-y|
\end{equation}
holds entrywise. Near $\zs$ put $x=\zs+mv+\omega$ with $l\omega=0$.
Primes denote coordinates after $j$ steps.

\begin{lemma}\label{lem:block}
Assume (G1). For some fixed $j$ and all sufficiently small $|m|+\norm{\omega}$,
\begin{align}
 |m'-\Lambda^jm|&\le C_j(m^2+\norm{\omega}^2),\label{eq:m}\\
 \norm{\omega'}&\le (0.973)^j\norm{\omega}+C_j m^2.\label{eq:w}
\end{align}
Estimate~\eqref{eq:m} holds for every fixed $j\ge1$ with a constant
depending on $j$. For the block length in \eqref{eq:w} there is a
size-independent $\rho>0$ such that
$T^j$ halves the distance to either $z_\pm$ within its ball of radius
$\rho$. The constants work for all sufficiently small fields.
\end{lemma}
\begin{proof}
One Taylor remainder has average absolute value bounded by
$C\norm{x-\zs}^2$ because $f''$ is bounded. Apply $l$, use
\eqref{eq:abs} for the intermediate states and sum the $j$ remainders
to obtain \eqref{eq:m}.

In the transverse direction a quadratic bound in the same RMS norm
would require control of large individual coordinates. Split $\omega=u+y$
where $y$ retains just the coordinates above $K\norm{\omega}$ in absolute value.
Then $\av(|y|)\le\norm{\omega}/K$. By \eqref{eq:abs} and \eqref{eq:gap}
the effect of deleting $y$ after $j$ steps and projecting by $Q$ is at most
\[
 \norm Q\big(\lambda^j/K+C(0.970)^j\big)\norm{\omega}.
\]
The orbit from $\zs+mv+u$ differs after $j$ steps from that starting
at $\zs+mv$ by $\Ls^j u$ up to RMS error
$C_j(|m|+K\norm{\omega})\norm{\omega}$. Indeed, along the interpolating segment
the sup distance to $\zs$ during these steps is at most
$C_j(|m|+K\norm{\omega})$ by \eqref{eq:abs}. Compare the derivative products
one factor at a time. The projected linear term is bounded by
$C(0.972)^j\norm{\omega}$, and the orbit from $\zs+mv$ contributes $O_j(m^2)$
after projection and subtraction of $\zs$. Choose $j$ large, then $K$
large, and finally shrink the neighborhood. This gives \eqref{eq:w}.
At $z_\pm$ repeat the argument with no expanding coordinate, identity
projection and linear bound $(0.49)^j$. Intermediate steps are controlled
by \eqref{eq:abs}, proving attraction of the entire ball.
\end{proof}

The uniform RMS radius requires some control beyond (G2).
Adjoin one disjoint copy of $K_4$ to each lift of a sequence satisfying
(G2). This preserves (G2) and violates (G1). Taking $z_-$ on the extra
copy and $z_+$ elsewhere gives a different fixed point within
$O(n^{-1/2})$ of $z_+$ in RMS.

\subsection{An exit test}\label{sec:exit}
We also need the same dynamics on the base with a small forcing term.
Set $\beta=\sqrt{2}r<0.970$. Consider either the exact orbit on a lift
or a base orbit $x_{t+1}=T_{\rm base}x_t+\eta_t$ with
$\norm{\eta_t}_\infty\le C_0\delta^2\beta^{2t}$ for fixed $C_0$
and $0\le\delta\le1$. Here $T_{\rm base}$ is \eqref{eq:T} on $K_4$.
Use $d_t=\norm{\omega_t}+\delta\beta^t$, taking $\delta=0$ for exact orbits.

\begin{lemma}\label{lem:exit}
Assume (G1), which also holds on the base. There are constants
$K_0,\epsilon>0$, uniform in size and $\delta$, such that if
$|m_t|+d_t<\epsilon$ and $|m_t|>K_0 d_t^2$, the orbit converges to
the outer point of sign $\sgn(m_t)$. Every orbit starting sufficiently
near the saddle in these coordinates either converges to an outer point
or satisfies $d_t=O(\gamma^t)$ and $m_t=O(\gamma^{2t})$.
\end{lemma}
\begin{proof}
On blocks of length $j$ the previous lemma gives
\begin{equation}\label{eq:exitblock}
 |m_{t+j}-\Lambda^j m_t|\le C_j(m_t^2+d_t^2),\qquad
 d_{t+j}\le(0.974)^j d_t+C_jm_t^2 .
\end{equation}
For the forced orbit the added error $O_j(\delta^2\beta^{2t})$
is absorbed in the second inequality for small $d_t$ since
$\beta<0.974$.
Fix $1<g_1<1.359^j$. In the region $|m_t|>K_0 d_t^2$, first take
$K_0$ large and then the neighborhood small. The sign persists and
$g_1|m_t|\le |m_{t+j}|\le C'_j|m_t|$.
Moreover $K_0d_{t+j}^2<g_1|m_t|$ since the upper limit of their ratio
is at most $(0.974)^{2j}/g_1<1$. Outside this region
$d_{t+j}\le\gamma^j d_t$ by substituting $m_t^2\le K_0^2d_t^4$.
Moreover $|m_{t+j}|=O_j(d_t^2)$ there. Thus even at the first block
entering the region we have
$|m_{t+j}|+d_{t+j}\le\gamma^j\epsilon+O_j(\epsilon^2)<\epsilon$
after shrinking $\epsilon$. If no block enters, iteration gives
$d_{t+qj}\le\gamma^{qj}d_t$. The intermediate times obey the asserted
rates by \eqref{eq:abs} and \eqref{eq:m} for shorter blocks, with
forcing error $O_j(d_t^2)$ over a block starting at $t$.

Choose $D>C_j/(1-(0.974)^j)$. Start with $|m_t|<s$ and
$d_t\le Ds^2$ for small fixed $s$. At block times the latter bound
persists up to and including the first exit $|m|\ge s$. After entry
into the sign-preserving region such an exit is inevitable, with
$s\le |m|\le C'_j s$. At zero field the scalar orbit from any such
$m$ reaches within $\rho/4$ of its outer point in $k_s$ steps with
$\lambda^{k_s}=O(s^{-a_0})$ for some $a_0<2$. To see this, take
$\sqrt\lambda<\lambda_0<\lambda$ and use $g(x)\ge\lambda_0 x$ near
zero on the positive side, followed by monotone convergence on a
compact interval away from zero. Use oddness on the negative side.
The transverse perturbation at exit costs $O(s^{2-a_0})$ by
\eqref{eq:abs}, and future forcing costs $O(s^{4-a_0})$.
Fix $s$ small first. For these finitely many steps the perturbation in
$\zs,v,T$ from small fields now leaves the orbit within $\rho/2$ of the
corresponding outer point. Block contraction, with a vanishing additive
error in the forced case, keeps it in the attracting ball and gives
convergence. Taking $\epsilon$ small enough to meet the starting bounds
finishes the proof.
\end{proof}

\section{The threshold on the covering tree}\label{sec:tree}

Use independent inputs on the universal covering tree, with Bernoulli
marks of parameter $p$. Write $X_t$ for the collection of twelve
one-message laws, indexed by directed type, and $y_t$ for their means.
We also use $y_t$ for the lift of this vector to any finite cover.
Let $\xi_i$ be independent copies of an initial log odds variable in
the half-log convention of \eqref{eq:T}.

\subsection{The asymmetry introduced in one sweep}
Only the law of $C\to D$ at time one depends on $p$. It is the law of
\begin{equation}\label{eq:seed}
 f\big(b+\xi_1+f(b+e(2I-1)+\xi_2+\xi_3)\big),
 \qquad I\sim{\rm Bernoulli}(p)
\end{equation}
with independent inputs. Indeed the fresh input is sent from the selected
type and the untouched one is sent from the other type. The relabeling
of the independent old inputs in \eqref{eq:seed} depends on the choice.
It gives a stochastic ordering in $p$. Under $\Uinit$ it need not give
a samplewise ordering for the actual two sweeps on the same messages.

On the tree each time-one message uses only the branch behind its
directed edge. In particular the mark at $C$ affects only $C\to D$.
This property persists under parallel updates. At each step the two
input laws in \eqref{eq:T} can therefore be combined independently.
Since $f$ is $r$-Lipschitz, bounded by $J$ in absolute value, and has
bounded second derivative, we have
\begin{equation}\label{eq:treeerr}
 \max_\alpha\Var X_t^\alpha\le J^2\beta^{2(t-1)},\qquad
 y_{t+1}=T_{\rm base}y_t+O(\beta^{2t}).
\end{equation}
Here and below a variable with the indicated law is denoted by the same
letter. The first inequality follows by comparing two independent copies
of the input sum, and the second by Taylor expansion at its mean.

At zero fields the means vanish at every time for every $p$. Choose
one time large enough for the forcing coordinate $\beta^t$ ($\delta=1$) in
Lemma~\ref{lem:exit} to be small, then take the fields small. By
finite-time continuity, uniformly on $[0,1]$, the means enter the
starting neighborhood of that lemma. The same holds for a parallel
first sweep. Thus the means converge to one of $z_+,z_-,\zs$. In the
last case,
\begin{equation}\label{eq:saddlerate}
 \norm{y_t-\zs}=O(\gamma^t),\qquad
 |l(y_t-\zs)|=O(\gamma^{2t}).
\end{equation}
Selection of either outer point is open in the parameters, since a
sufficiently late finite iterate in a smaller attracting ball, with
the forcing tail sufficiently small, certifies that choice.

The constants at the saddle are uniform for small fields. The entry
time above is fixed, and the block decay in Lemma~\ref{lem:exit}
is uniform once the orbit stays near the saddle.

\subsection{Influence along one path}
For the tree recursion at a parameter selecting $\zs$, regard the
time-one messages in the computation of a single root output as the
leaves. These leaves are independent. Let $a_i^\star$ be the input argument of
$f$ at the saddle along a path from a leaf to the root, in propagation
order.

\begin{lemma}\label{lem:path}
For any $-J\le u\le u'\le J$ substituted at that leaf, the expected
increase at time $t$ is bounded above and below by constant multiples of
\[
 (u'-u)\prod_{i=1}^{t-1} f'(a_i^\star).
\]
The constants are positive and independent of the path, $t$ and
the sufficiently small fields. The same bounds hold
if the other leaves independently use either of two ordered tree laws
both selecting $\zs$.
\end{lemma}
\begin{proof}
Interpolate the input between $u$ and $u'$. At step $i$, the lateral
input differs from its saddle value in mean absolute deviation by
$O(\gamma^i)$ by \eqref{eq:treeerr}--\eqref{eq:saddlerate}.
In the mixed case a monotone coupling sandwiches each lateral input
between the two pure versions, so the sum of the two bounds suffices.
Let $\zeta_i$ be the absolute error of the lateral input. The $\zeta_i$ are
independent because their branches are disjoint, $0\le \zeta_i\le 2J$
and $\E \zeta_i\le C\gamma^i$. The error carried on the path is initially
bounded and after each step is at most $r$ times the sum of the two
incoming errors. Thus for the actual arguments $a_i$,
\[
 H_t=\sum_{i=1}^{t-1}|a_i-a_i^\star|
 \le C\left(1+\sum_{i=1}^{t-1}\zeta_i\right),\qquad
 \E\exp(2H_t)\le C'\prod_{i=1}^{t-1}(1+C'\E \zeta_i)\le C'' .
\]
The second inequality uses the chord bound for the exponential on
a bounded interval. Since $|(\log f')'|\le 2$, the ratio of the
actual derivative product to the saddle product is between
$\exp(-2H_t)$ and $\exp(2H_t)$. Jensen's inequality bounds the
expectation of the former away from zero. Integrate over the
interpolated value.
\end{proof}

For $p<p'$ the time-one laws are stochastically ordered with a strict
mean increase in \eqref{eq:seed}. If both parameters selected the saddle,
replace the leaves one at a time in an ordered coupling.
Lemma~\ref{lem:path} and summation with $l$ give
\[
 l(y_t(p')-y_t(p))
 \ge c\,l\Ls^{t-1}(y_1(p')-y_1(p))
 =c\Lambda^{t-1}l(y_1(p')-y_1(p)).
\]
The left side is bounded. This proves uniqueness of a parameter
selecting the saddle. At any such parameter the same leaf calculation
also gives
\begin{equation}\label{eq:response}
 \Lambda^{-t} l\,\partial_p y_t(p)\ge c_*>0.
\end{equation}
Indeed, the finite-time mean is a polynomial in $p$. Differentiation
sums the expected differences when a single mark is forced first to
one and then to zero. Each relevant time-one leaf has a separate mark,
and the mean increase at a $C\to D$ leaf is a fixed positive number.

\subsection{Existence, sign and passage to finite lifts}
At $b=0$, exchanging $A,B$ and reversing all spins preserves the
recursion in law at $p=1/2$. This forces the saddle limit. Uniqueness
and stochastic order imply that $p=0,1$ select the negative and
positive branches, respectively. Both selections persist for all
sufficiently small $b>0$. By openness and connectedness there is then
a unique intervening $\ps$ selecting the saddle.

The fully parallel recursion and the two-batch sweep with $p=1/2$
both select the saddle when $b=0$. Increasing $b$ with the same
random inputs increases every message. In contrast, every coordinate
of $\zs$ strictly decreases with $b$ near zero fields. Its derivative
at $(e,b)=(0,0)$ is the constant $r/(1-\lambda)<0$ by implicit
differentiation. Thus both recursions select $z_+$ for small $b>0$,
giving $\ps<1/2$.

Under $\Zinit$ with a parallel start, every time slice is deterministic
and constant on directed types. Its twelve values obey $T_{\rm base}$
on any lift, exactly as on the tree. Thus convergence to $z_+$ in
this case holds for every finite lift.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:A}]
For a limiting parameter away from $\ps$, choose a fixed time $t$
at which the mean squared deviation on the tree from the selected
outer point is below $\rho^2/4$ in every type. This is possible by
\eqref{eq:treeerr}. By (G2), boundedness after one sweep and continuity
at fixed time, on the lift the expectation of the average squared
deviation is below $\rho^2/2$ for all sufficiently large $n$.
Changing any one independent input affects only a bounded number
of terms for fixed $t$, hence changes the average by $O_t(1/n)$.
The bounded differences inequality gives probability $e^{-\Omega(n)}$
of missing the RMS ball of radius $\rho$. Apply Lemma~\ref{lem:block}.
The same proof covers a parallel start under $\Uinit$. For the fixed count, take
$p_n=k/n$ and condition on exactly $k$ ones. This is a binomial mode
of probability at least $1/(n+1)$, which preserves the exponential bound.
Section~\ref{sec:geom} gives the remaining assertions.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:restart}]
With probability at least $e^{-CN}$ every initial message under $\Uinit$
lies in the sup-norm box about $z_+$. Any partial parallel update keeps
this box invariant and parallel iteration there is contractive.
The upper bound follows from selection of $z_-$ at $p=0$.
A union bound over $R_N$ negative-first runs and one positive-first
run proves the simultaneous claim.
\end{proof}

\section{Fluctuations up to logarithmic depth}\label{sec:fluct}

We now work at the tree threshold, with independent Bernoulli marks
of parameter $\ps$. The task is to follow the unstable coordinate long
enough that its fluctuations dominate the quadratic error in the exit
test. Define
\begin{equation}\label{eq:times}
 t_n=\lceil\log_2 n\rceil,\qquad A_n=\Lambda^{t_n}/\sqrt n .
\end{equation}
We have $A_n\to0$ because $\lambda<\sqrt 2$. The other numerical
margins used below are
\begin{equation}\label{eq:rates}
 \gamma^2<1.359/\sqrt2,\qquad
 \lambda\gamma<1.359,\qquad
 \lambda^2/1.359<\sqrt2.
\end{equation}
The first makes the squared transverse error negligible at $t_n$.
The last two allow us to approximate fluctuations at $t_n$ by
fluctuations at a fixed, large time.

\subsection{A two-path condition}
Index the independent primitive inputs (initial messages and marks)
by $i$. Let $H_{\alpha i}$ be the zero-one incidence matrix of inputs
that can affect the time-one message on arc $\alpha$, using the union
over the two choices. Use the actual dependencies after the cancellation
in Figure~\ref{fig:sweep}. Thus only $C\to D$ uses a mark. Equivalently,
trace its two possible expressions in \eqref{eq:seed} back to the original
arcs, and trace all other expressions back through at most two updates.
We include the formal initial inputs even under $\Zinit$.
Row and column sums of $H$ are bounded by constants. Set
\[
 P=B/2,\quad U_t=P^{t-1}H,\quad K_t=2J L^{t-1}H.
\]
Write $x_t^{(i)}$ for the state after changing just input $i$, and
$x_t^{\alpha,(i)}$ for its entry on arc $\alpha$. By \eqref{eq:abs},
\begin{equation}\label{eq:influence}
 |x_t^\alpha-x_t^{\alpha,(i)}|\le K_t(\alpha,i)
     =2J\lambda^{t-1}U_t(\alpha,i).
\end{equation}
The row and column sums of $K_t$ are $O(\lambda^t)$.
Writing $\alpha_1,\alpha_2$ for the two input arcs of $\alpha$, our
additional hypothesis (G3) is
\begin{equation}\label{eq:overlap}
 c_t(G):=\frac1{12n}\sum_\alpha\sum_i
 U_t(\alpha_1,i)U_t(\alpha_2,i)
 \le\frac{(1+\log n)^6}{n},\qquad 1\le t\le t_n .
\end{equation}
The two factors average over two independent backward nonbacktracking
walks. We control the overlap of their input sets, allowing many cycles
in a full computation neighborhood.

\begin{prop}\label{prop:lifts}
For the lift given by six independent uniform perfect matchings,
there are sets of probability $1-o(1)$ such that every sequence drawn
from the sets satisfies (G1)--(G3). In particular the conditional
probabilities in Theorems~\ref{thm:A} and~\ref{thm:B} and
Corollary~\ref{cor:restart} have the stated asymptotics on typical lifts.
\end{prop}
\begin{proof}
The old nonconstant adjacency eigenvalues equal $-1$.
Since $a>2\sqrt 2$, (G1) follows from the random-lift bound
\cite[Corollary 24]{Bord}. At fixed radius a breadth-first exploration
makes a bounded number of queries with collision probability $O(1/n)$.
For (G2) use Markov's inequality and a diagonal sequence of radii growing
sufficiently slowly, with the allowed fraction tending to zero.

For \eqref{eq:overlap} expose the two paths of length $t-1$ from the
two distinct incoming arcs, together with the bounded final branches
needed by $H$. Count their common starting vertex only once.
Until the first additional vertex identification, each extension into
an unexposed edge queries an unused matching entry, possibly in reverse.
Nonbacktracking excludes the arrival edge. Expose shared prefixes
within the bounded terminal branches just once.
Each query hits an already exposed sheet of the required type with
conditional probability $O((t+2)/(n-O(t+2)))$. In the absence of an
identification the two terminal input sets are disjoint. Their
intersection has bounded size even on collision. Thus
$\E_G c_t=O((t+2)^2/n)$ and Markov's inequality summed over $t\le t_n$
gives (G3) with probability tending to one. The deterministic results
apply to every sequence in the intersection, yielding convergence
in probability over the lift for the limiting probabilities.
\end{proof}

\subsection{Bias from cycles}
We give the decoupling estimate used to compare the lift to the tree.
If $X,Y$ are functions of independent inputs, with coordinate oscillations
$u_i,v_i$, and $Y'$ is an independent copy, then
\begin{equation}\label{eq:decouple}
 |\E g(X,Y)-\E g(X,Y')|
 \le \|\partial_{12}g\|_\infty\sum_i u_i v_i .
\end{equation}
Replace the inputs to $Y$ by independent copies one by one.
In a single difference, replacing the same input of $X$ by a third
independent copy makes the expectation zero. Subtract that difference
and bound the resulting rectangular increment.

Let $d_t^\alpha$ be the supremum of the absolute difference of the
expectations on arc $\alpha$ on the lift and its counterpart on the
tree, over tests $\varphi$ with
$|\varphi'|\le 1$, $|\varphi''|\le C_2$,
$C_2=\max(1,\norm{f''}_\infty/(r-r^2))$.
We have $d_1=0$ on every lift, including $K_4$ itself. Conditional on
the choice, a second-batch update at a tail of type $X$ reads at most
one fresh input, say $Y\to X$. The two raw inputs to that message
have distinct types ending at $Y$. The other raw input ends at $X$.
Thus even a triangle cannot identify two of the initial directed
messages. When both inputs are old they already have distinct types.
To compare the next step, apply \eqref{eq:decouple} to
$g(x,y)=\varphi(f(h+x+y))$, and then replace each marginal by the
corresponding tree law. For fixed $y$ the first derivative in $x$
is bounded by $r$ and the second by
$C_2r^2+\norm{f''}_\infty\le r C_2$. Thus
\[
 d_{t+1}^\alpha\le r(d_t^{\alpha_1}+d_t^{\alpha_2})
      +C\sum_i K_t(\alpha_1,i)K_t(\alpha_2,i).
\]
Averaging and summing a geometric series using $\lambda>1$ gives
\begin{equation}\label{eq:bias}
 \av(|\E x_t-y_t|)\le\av(d_t)
 \le C(1+\log n)^6\lambda^{2t}/n,\qquad t\le t_n .
\end{equation}

\subsection{Mean square error and propagation of the centered fluctuation}
For a function of independent inputs we use the variance bound by
the sum of the mean squared changes under independent resampling of
one coordinate. It follows by exposing the inputs in sequence and
applying conditional Jensen to each martingale difference.
The squared row norms in \eqref{eq:influence} satisfy
\[
 \sum_i K_t(\alpha,i)^2\le C\big((0.970)^{2t}+\lambda^{2t}/n\big).
\]
Indeed $H$ has bounded Euclidean operator norm, the constant part of
$L^{t-1}$ has row norm $O(\lambda^t/\sqrt n)$, and the remaining part
is bounded by \eqref{eq:gap}. Use this variance bound, the squared
bias bounded by a constant times the absolute bias in \eqref{eq:bias},
and \eqref{eq:saddlerate} to obtain
\begin{equation}\label{eq:Bt}
 B_t:=(\E\norm{x_t-\zs}^2)^{1/2}
 \le C\left(\gamma^t+(1+\log n)^3\lambda^t/\sqrt n\right).
\end{equation}
In particular, by \eqref{eq:rates},
\begin{equation}\label{eq:small}
 B_{t_n}^2=o(A_n),\qquad
 \E l(x_{t_n}-\zs)=o(A_n).
\end{equation}
For the second bound use \eqref{eq:bias} and the faster, projected
rate in \eqref{eq:saddlerate}.

Define
\[
 Z_{n,t}=\sqrt n\,\Lambda^{-t}l(x_t-\E x_t),\qquad
 R(x)=T(x)-\zs-\Ls(x-\zs).
\]
Then
\[
 Z_{n,t+1}-Z_{n,t}=\sqrt n\,\Lambda^{-t-1}
       \big(lR(x_t)-\E lR(x_t)\big).
\]
For $M=B^{\mathsf T}B$ the mean value theorem gives
\begin{equation}\label{eq:R}
 |l(R(x)-R(x'))|
 \le\frac Cn\sum_\alpha |x^\alpha-x'^\alpha|
       [M(|x-\zs|+|x'-\zs|)]_\alpha.
\end{equation}
Indeed the scalar remainder difference is bounded by the input-sum
difference times the sum of the two distances of the arguments from
the expansion point. Move one $B$ to the other side of the sum.
For input $i$ apply Cauchy--Schwarz with weights $K_t(\alpha,i)$.
The resampled vector has the original law. Using first the column sums
and then the row sums of $K_t$, and boundedness of $M$, gives
\[
 \Var(lR(x_t))\le
 \frac{C\lambda^t}{n^2}\sum_{\alpha,i}K_t(\alpha,i)
 \E\big([M|x_t-\zs|]_\alpha^2\big)
 \le \frac Cn\lambda^{2t} B_t^2 .
\]
Consequently, for fixed $m$,
\begin{equation}\label{eq:tail}
 \max_{m\le u\le t_n}\norm{Z_{n,u}-Z_{n,m}}_{L^2}
 \le C\sum_{t=m}^{t_n-1}(\lambda/\Lambda)^t B_t
 \le C(\lambda\gamma/\Lambda)^m+o_n(1).
\end{equation}
The second summand in \eqref{eq:Bt} contributes at most
$C(1+\log n)^4(\lambda^2/\Lambda)^{t_n}/\sqrt n=o(1)$.

\subsection{A joint central limit theorem}
Let $K=\sum_c I_c$ and $W_n=(K-n\ps)/\sqrt n$.
For fixed $m$, $(Z_{n,m},W_n)$ has a centered Gaussian limit.
Indeed every linear combination is a sum of bounded centered local
terms divided by $\sqrt n$. Join two terms when their input neighborhoods
of radius $m+2$ intersect. This dependency graph has degree bounded
in terms of $m$. The variance converges by (G2), since only pairs
within bounded distance matter and the limiting rooted neighborhoods
and their type proportions are fixed. More explicitly, one may assign
the three outgoing summands and, for type $C$, the mark summand to
each vertex, absorbing the type weights of $nl$ in the local score.
The limiting variance is then the sum over four root types of the
covariances of the root score with all scores in the overlapping tree
neighborhoods. Joint cumulants vanish for a disconnected tuple by
independence. There are $O_{m,j}(n)$ connected $j$-tuples, including
repetitions. Thus cumulants of order $j\ge3$ are $O_{m,j}(n^{1-j/2})$.
The method of moments proves the claim, allowing a degenerate Gaussian.

By \eqref{eq:tail} the limiting standard deviations and covariances
are Cauchy as $m\to\infty$. The same bound transfers the distributional
limit, for example by bounded Lipschitz tests. We obtain
\begin{equation}\label{eq:joint}
 (Z_{n,t_n},W_n)\ \Rightarrow\ (Z,W),\qquad
 \begin{pmatrix}Z\\W\end{pmatrix}
 \sim\mathcal N\left(0,
 \begin{pmatrix}\sigma^2&v_0\chi\\v_0\chi&v_0\end{pmatrix}\right),
\end{equation}
where
\begin{equation}\label{eq:constants}
 \sigma^2=\lim_{m\to\infty}\lim_{n\to\infty}\Var Z_{n,m},
 \qquad \chi=\lim_{m\to\infty}\Lambda^{-m}l\,\partial_p y_m(\ps).
\end{equation}
For the second identity differentiate the finite Bernoulli product,
giving $\Cov(Z_{n,m},W_n)=v_0\Lambda^{-m}l\,\partial_p\E_p x_m|_{p=\ps}$.
At fixed $m$ the derivative is local with bounded polynomial degree,
so (G2) passes it to the tree. Equation~\eqref{eq:response} gives
$\chi>0$. So far we know $\sigma^2\ge v_0\chi^2$.

\section{Selection with and without count fluctuations}\label{sec:selection}

Two issues remain. A Gaussian limit can have zero variance after the
total count is removed. Even with positive variance, weak convergence
alone does not identify a conditional law at one lattice point.

\subsection{A source of randomness orthogonal to the count}
We prove
\begin{equation}\label{eq:strict}
 \Var(Z-\chi W)=\sigma^2-v_0\chi^2>0 .
\end{equation}
It suffices to exhibit centered statistics $V_n$ of bounded variance
uncorrelated with $W_n$, whose covariance with $Z_{n,m}$ has a fixed
sign and stays bounded away from zero as $n\to\infty$ and then
$m\to\infty$. Indeed apply Cauchy--Schwarz to
$Z_{n,m}-\chi W_n$ and $V_n$, and use \eqref{eq:tail}.

\paragraph{Independent uniform initialization.}
For $\Uinit$ sum the signs of the initial $D\to A$ log odds and divide
by $\sqrt n$. This has variance one and is independent of the marks.
At fixed marks, all updates are increasing in their input messages.
Compare the conditional positive and negative samples of a single
$D\to A$ variable. Its covariance test gives half the difference
of conditional means. The $A\to C$ message at time one always reads
this variable in its initial state, so its mean increase is a positive
constant. In a root computation on the tree retain only paths from
such leaves. Their primitive inputs are disjoint, and all other
contributions are nonnegative. Lemma~\ref{lem:path} and (G2) give
\[
 \lim_{n\to\infty}\Cov(Z_{n,m},V_n)
 \ge c\Lambda^{-m}l\Ls^{m-1}\one_{A\to C}
 =c\Lambda^{-1}l\one_{A\to C}>0.
\]
Here $\one_{A\to C}$ is the directed type indicator on the base.
For fixed $m$ the limiting covariance is local, as in \eqref{eq:joint}.

\paragraph{Neutral initialization.}
For $\Zinit$ every random input is a mark. A linear statistic of marks
does not distinguish the positions in the tree limit after type
averaging. We use three marks whose paths merge in two stages.
At a vertex of type $D$, trace backwards the following three type
sequences, written in propagation order.
\begin{equation}\label{eq:three}
 C\,D\,A\,C\,D,\qquad C\,D\,B\,C\,D,\qquad C\,D\,A\,B\,D .
\end{equation}
The first two share their final edge. Write $I_1(v),I_2(v),I_3(v)$
for the marks at the three starting vertices for center $v$. Set
\[
 V_n=\frac1{\sqrt n}\sum_{v:\,D}\prod_{i=1}^3(I_i(v)-\ps),
\]
omitting centers whose radius-five ball is not a tree. The starting
vertices are distinct. Thus $V_n$ is centered, has zero covariance with
$W_n$, and has bounded variance by locality.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.64cm,y=.76cm,>=stealth,
 vertex/.style={draw=ink,fill=white,circle,inner sep=2.2pt,minimum size=6mm},
 start/.style={vertex,draw=pine,fill=pine!10,text=pine}]
\foreach \i/\y/\z in {1/1.4/A,2/0/B,3/-1.4/A}{
 \node[start] (c\i) at (0,\y) {$C$};
 \node[vertex] (d\i) at (1,\y) {$D$};
 \node[vertex] (u\i) at (2,\y) {$\z$};
 \node[anchor=east,text=pine] at (-.25,\y) {$I_{\i}$};
 \draw[->,pine,thick] (c\i)--(d\i);
 \draw[->,ink] (d\i)--(u\i);
}
\node[vertex] (g) at (3,.7) {$C$};
\node[vertex] (h) at (3,-1.4) {$B$};
\node[vertex] (v) at (4,0) {$D$};
\node[vertex] (o) at (5,0) {$A$};
\draw[->,ink] (u1)--(g);
\draw[->,ink] (u2)--(g);
\draw[->,ink] (u3)--(h);
\draw[->,ink] (g)--(v) node[midway,above right=-1pt,font=\small] {$g$};
\draw[->,ink] (h)--(v) node[midway,below right=-1pt,font=\small] {$h$};
\draw[->,clay,very thick] (v)--(o);
\foreach \x/\t in {.5/1,1.5/2,2.5/3,3.5/4,4.5/5}
  \node[font=\footnotesize,text=ink] at (\x,2.23) {$t=\t$};
\end{tikzpicture}
\caption{A triple on the covering tree. Each horizontal step represents
one update. The marked signals first share a single output at time five.
Off-path inputs are suppressed.}\label{fig:triple}
\end{figure}

The radius-five condition defines the statistic. To compute its
covariance with $Z_{n,m}$ for fixed $m\ge5$, use the larger ball of
radius $2m+6$ about each center. A contributing time-$m$ output
must read a marked source at distance four from the center. The path
to its head and the paths back to its other inputs each cost at most
$m+1$ further edges. By (G2) all but $o(n)$ centers have a tree ball
of this larger radius. Each such center has the same local covariance
sum as on the tree, and the remaining sums are bounded for fixed $m$.
After averaging this proves convergence to the tree value.

Averaging against the product of centered marks gives $v_0^3$ times
the expected triple difference (value at one minus value at zero
in each argument). Every output depending on all three must pass
through the displayed $D\to A$ at time five. Indeed the first and third
sources are distance eight apart. Their distances to the output head
must coincide, since each mark starts only on $C\to D$ at time one.
Their two paths therefore merge at the midpoint $D$ and leave through
its unused neighbor $A$. The second path joins the first one step earlier.

Let $x_1,x_2,x_3$ now denote the three time-one values, interpolated
between their two possible endpoints. With all other inputs fixed, an
output reached by these paths takes the form
$F(g(x_1,x_2)+h(x_3))$. Here $g,h$ are the time-four values shown in
Figure~\ref{fig:triple} and $F$ is a composition of maps $u\mapsto f(u+c)$
beginning with the time-five update. Its mixed third derivative in the
three inputs is
\begin{equation}\label{eq:triple}
 F'g_1g_2 h'\left(
       \frac{F'''}{F'}+\frac{F''}{F'}\frac{g_{12}}{g_1g_2}\right).
\end{equation}
The parenthesis is strictly negative, uniformly in the length of the
remaining path, for small enough fields. To prove this, write
$F=\arct\circ M_0\circ\tanh$ for a fractional linear map $M_0$ by the
addition formula. The Schwarzian chain rule, or direct differentiation,
gives
\[
 \frac{F'''}{F'}-\frac32\left(\frac{F''}{F'}\right)^2
     =-2(1-(F')^2)\le-2(1-r^2).
\]
In the derivative of $\log F'$ the term of index $j\ge1$ is bounded
by $2r^{j-1}$. For any fixed initial number of steps all the arguments,
including the interpolated ones, tend uniformly to zero with the fields
under $\Zinit$. Since $f''(0)=0$, these terms tend to zero. The remaining
tail is bounded by a geometric sum. Hence $F''/F'$ is uniformly small.
At the first merger $g_{12}/(g_1g_2)$ equals $f''/(f')^2$ evaluated
there, which tends uniformly to zero as well.

The positive factors $g_1,g_2,h'$ involve finitely many steps and have
uniform positive lower bounds. Each time-one increment has the same
strictly positive length for fixed fields, by \eqref{eq:seed}.
Integrate \eqref{eq:triple} over the three intervals. The time-five
derivative is bounded below on the compact input range, and subsequent
lateral inputs are independent of the triple. The derivative-product
estimate in the proof of Lemma~\ref{lem:path} therefore bounds the
expected absolute triple difference below by a positive constant times
the saddle path weight from time five onwards. All contributions have
the same sign. The $n$ centers cancel the $1/n$ factor of the lifted
left eigenvector. Summing the forward paths from the common arc gives
\[
 \lim_{n\to\infty}\Cov(Z_{n,m},V_n)
 \le -c\Lambda^{-m}l\Ls^{m-5}\one_{D\to A}
 =-c\Lambda^{-5}l\one_{D\to A}<0.
\]
This proves \eqref{eq:strict} in both cases.

\subsection{Bernoulli choices}
At time $t_n$ put
\[
 Y_n=\frac{l(x_{t_n}-\zs)}{A_n},\qquad
 D_n=\frac{\norm{x_{t_n}-\zs}^2}{A_n}.
\]
By \eqref{eq:small} and \eqref{eq:joint},
$(Y_n,D_n,W_n)\Rightarrow(Z,0,W)$ at $\ps$.
For $p_n=\ps+s_n/\sqrt n$ with $s_n\to s$, the log likelihood ratio
relative to $\ps$ is
\[
 s_n W_n/v_0-s_n^2/(2v_0)+o_{\PP}(1).
\]
The likelihood ratio has bounded second moment
$(1+s_n^2/(nv_0))^n$. We may thus pass to the exponentially tilted
Gaussian limit by truncation. It sends $Y_n$ to
$\mathcal N(\chi s,\sigma^2)$ and keeps $D_n\to0$ in probability.
With probability tending to one we are in the neighborhood of
Lemma~\ref{lem:exit}. Its sign test is satisfied whenever
$|Y_n|>C D_n$ there, since $Q=I-vl$ is uniformly bounded.
The limiting normal law has no atom at zero. This proves
\eqref{eq:bern} and the complementary probability.

\subsection{A fixed number of choices}
To go from an interval of counts to an exact count we use a uniform
random permutation of the $n$ positions, independent of the initial
messages and of $K\sim{\rm Bin}(n,\ps)$. Place ones in the first $k$
positions and write $[k]$ on the resulting variables. Taking $k=K$
recovers the Bernoulli experiment. Write
$b_{t,k}=\E\av(|x_t^{[k]}-\zs|)$. For $0<h<1$ let
\[
 I_n=\{k:|k-k_n|\le h\sqrt n+1\}.
\]
All counts in this interval and their complements are of order $n$.

\begin{lemma}\label{lem:equicont}
With the permutation and the initial messages shared across counts,
\[
 \limsup_{n\to\infty}\E\max_{k\in I_n}
 \big(|Y_n^{[k]}-Y_n^{[k_n]}|+|D_n^{[k]}-D_n^{[k_n]}|\big)
 \le C\sqrt h .
\]
\end{lemma}
\begin{proof}
For consecutive counts in $I_n$ we claim
\begin{align}
 \E|Y_n^{[k+1]}-Y_n^{[k]}|
 &\le \frac C{\sqrt n}\left(1+
 \sum_{t=1}^{t_n-1}(\lambda/\Lambda)^t
        (b_{t,k}+b_{t,k+1})\right),\label{eq:stepy}\\
 \E|D_n^{[k+1]}-D_n^{[k]}|
 &\le\frac C{\sqrt n}(\lambda/\Lambda)^{t_n}
         (b_{t_n,k}+b_{t_n,k+1}).\label{eq:stepq}
\end{align}
To see this, expand the projected iteration as
\[
 Y_n=\sqrt n\,\Lambda^{-1}l(x_1-\zs)
 +\sqrt n\sum_{t=1}^{t_n-1}\Lambda^{-t-1}lR(x_t).
\]
The first difference costs $O(1/\sqrt n)$ by the column bound in
\eqref{eq:influence}. In \eqref{eq:R} consider separately the part
involving the distance at count $k$ and the part involving count $k+1$.
Condition on the initial messages and the current set for the former,
and on the initial messages and the enlarged set for the latter.
The index $i$ of the changed mark is respectively uniform in the
complement or uniform in the enlarged set. Thus the conditional mean of
$K_t(\alpha,i)$ in either term is at most $C\lambda^t/n$ by the row
bound. This proves \eqref{eq:stepy} and factoring the difference
of squares gives \eqref{eq:stepq}. No samplewise monotonicity is needed.

Stirling's formula gives $\PP(K=k)\ge c/\sqrt n$ throughout $I_n$,
uniformly for $s$ in a compact set. Since
$b_{t,k}^2\le\E\norm{x_t^{[k]}-\zs}^2$, Cauchy--Schwarz gives
\[
 n^{-1/2}\sum_{k\in I_n} b_{t,k}
       \le C\sqrt{h+n^{-1/2}}\,B_t.
\]
Sum \eqref{eq:stepy}--\eqref{eq:stepq} over the interval. The geometric
sum estimated in \eqref{eq:tail} stays bounded, proving the lemma.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:B}]
Under $K\in I_n$, the law of $(Y_n^{[K]},D_n^{[K]})$ converges to
the law of $(Z,0)$ given $|W-s|\le h$, since the interval boundaries
have zero limiting mass. The maximum in Lemma~\ref{lem:equicont}
depends only on the permutation and initialization and is therefore
independent of this conditioning event. So is the target pair at
$k_n$. For bounded Lipschitz tests, replace $K$ by $k_n$ at limiting
cost $O(\sqrt h)$ and let $h\downarrow0$. Gaussian conditioning gives
\[
 (Y_n^{[k_n]},D_n^{[k_n]})\Rightarrow
 \big(\mathcal N(\chi s,\sigma^2-v_0\chi^2),\,0\big).
\]
Use \eqref{eq:strict} and the same exit test to conclude \eqref{eq:fixed}.
\end{proof}

\subsection{Why the widths separate at small fields}\label{sec:widths}

The count contribution to $w^2$ is always $v_0$. To understand the
other contribution we compare the fluctuation orthogonal to the count
with the response $\chi$. The mixed derivative in \eqref{eq:triple}
gives a lower bound under $\Zinit$. We also need an upper bound
covering \emph{all} effects of placement.

\begin{proof}[Proof of Corollary~\ref{cor:widths}]
For either initialization, at $b=0$ the parameter $p=1/4$ selects the
negative point. By openness we may decrease $b_0(e)\le e$ so that
$1/4<\ps<1/2$ for both initializations. In particular $v_0$ is bounded
away from zero. All comparison constants below are uniform in the
resulting field range. We work at the corresponding threshold.

\emph{Response.}
Couple the two laws in \eqref{eq:seed} using common $\xi_1,\xi_2,\xi_3$.
The expected increment from replacing $-e$ by $e$ is comparable to $e$.
The upper bound follows from the Lipschitz property. For the lower
bound restrict to $|\xi_i|\le1$ for all three inputs, where both
derivatives have a uniform positive lower bound. This comparison is
between laws. Under $\Uinit$ a change of the mark on the same initial
sample can have an order-one effect even when $e$ vanishes.
Apply both bounds of Lemma~\ref{lem:path} to the differentiated
leaf sum in \eqref{eq:response}. Since $l$ on the base is uniformly
positive and $l\Ls^{t-1}=\Lambda^{t-1}l$,
\[
 \Lambda^{-t} l\,\partial_p y_t(\ps)
 \asymp e\,\Lambda^{-1}l\one_{C\to D}\asymp e.
\]
Pass to the limit in \eqref{eq:constants} to get $\chi\asymp e$.

\emph{Uniform random messages.}
Bounded differences at time one give $\norm{Z_{n,1}}_{L^2}\le C$.
Taking $n\to\infty$ in \eqref{eq:tail} with $m=1$ gives $\sigma\le C'$
since $\lambda\gamma/\Lambda$ is uniformly below one. In the sign
test of Section~\ref{sec:selection}, the difference of conditional means
of the time-one $A\to C$ message is strictly positive even at zero
field, by strict monotonicity in the old $D\to A$ input. Continuity
and Lemma~\ref{lem:path} therefore give a uniform positive lower bound
on the covariance used in that test. By orthogonality to $W_n$,
$\sigma^2-v_0\chi^2\asymp1$. This proves both estimates for $\Uinit$.

\emph{Neutral messages.}
Here $\norm{\zs}_\infty=O(e)$ by smoothness. All time-one messages
are $O(e)$. On the tree a time-$t$ message depends on $2^{t-1}$
independent time-one leaves, each with influence at most $Ce r^{t-1}$.
Integrating the bounded differences tail gives
$\norm{X_t^\alpha-y_t^\alpha}_{L^4}\le Ce\beta^{t-1}$ uniformly in
the directed type $\alpha$. The forcing term in \eqref{eq:treeerr}
is consequently $O(e^2\beta^{2t})$. Apply Lemma~\ref{lem:exit}
from time one with $\delta=e$. At the threshold the orbit cannot
enter the sign-preserving region. Thus $d_1=O(e)$ and
$d_{1+qj}\le\gamma^{qj}d_1$ at block times, with the expanding
coordinate bounded by $K_0 d_{1+qj}^2$. Including the intermediate
times gives
\begin{equation}\label{eq:fourth}
 \max_\alpha\norm{X_t^\alpha-\zs^\alpha}_{L^4}\le Ce\gamma^t .
\end{equation}

We now estimate the nonlinear remainder on the finite lift. Put
\[
 G_\alpha(x)=|(B(x-\zs))_\alpha|,
 \qquad F_\alpha(x)=eG_\alpha(x)+G_\alpha(x)^2 .
\]
Since $f''(0)=0$, $f'''$ is bounded and every saddle argument is
$O(e)$, the derivative of the scalar Taylor remainder at displacement
$u$ is bounded by $C(e|u|+u^2)$. For $x=x_t$ and
$x'=x_t^{(i)}$ with mark $i$ resampled, this gives
\[
 |R^\alpha(x)-R^\alpha(x')|
 \le C[B|x-x'|]_\alpha\big(F_\alpha(x)+F_\alpha(x')\big).
\]
Let $H_{\rm mark}$ be the columns of $H$ indexed by marks.
The first factor $[B|x-x'|]_\alpha$ is bounded by entry $(\alpha,i)$
of $M_t=Ce B L^{t-1} H_{\rm mark}$ because the initial increment
on the single affected arc is $O(e)$. The row and column sums of $M_t$
are $O(e\lambda^t)$. As in the variance estimate after \eqref{eq:R},
use $l_\alpha\le C/n$, resample one mark at a time and apply
Cauchy--Schwarz with the corresponding column as weights. This gives
\begin{align*}
 n\Var(lR(x_t))
 &\le \frac{Ce\lambda^t}{n}
       \sum_{\alpha,i} M_t(\alpha,i)\E F_\alpha(x_t)^2\\
 &\le Ce^2\lambda^{2t}\frac1{12n}\sum_\alpha \E F_\alpha(x_t)^2.
\end{align*}
For fixed $t$ the average tends to its tree value by (G2) and
boundedness. By \eqref{eq:fourth} that value is at most
$Ce^4\gamma^{2t}$. Hence
\[
 \limsup_{n\to\infty}
 \norm{Z_{n,t+1}-Z_{n,t}}_{L^2}
 \le Ce^3(\lambda\gamma/\Lambda)^t .
\]
At time one $Z_{n,1}$ is exactly a multiple of $W_n$, since only
$C\to D$ varies and $l$ is constant within each type. For any fixed
$m$ we may therefore sum the preceding bounds to obtain
\[
 \limsup_{n\to\infty}\inf_{a\in\R}\norm{Z_{n,m}-aW_n}_{L^2}
 \le\limsup_{n\to\infty}\norm{Z_{n,m}-Z_{n,1}}_{L^2}
 \le Ce^3\sum_{t=1}^{m-1}(\lambda\gamma/\Lambda)^t .
\]
The squared infimum equals
$\Var Z_{n,m}-\Cov(Z_{n,m},W_n)^2/v_0$. The covariance limits in
Section~\ref{sec:fluct} and the uniform geometric bound give
$\sigma^2-v_0\chi^2\le Ce^6$ on sending $m\to\infty$.

For the reverse bound return to \eqref{eq:triple}. Each of the three
integration intervals has length comparable to $e$. The parenthesis
is bounded above by a strictly negative constant, uniformly in the
path length, by the Schwarzian estimate there. The finitely many
derivatives up to the merger have uniform positive lower bounds.
The subsequent path comparison is uniform by Lemma~\ref{lem:path}.
Thus for each fixed $m\ge5$ the limiting covariance with $V_n$ is at
most $-ce^3$, with the same $c>0$ for every $m$. As $V_n$ has uniformly
bounded variance and is orthogonal to $W_n$, Cauchy--Schwarz followed
by $m\to\infty$ yields $\sigma^2-v_0\chi^2\ge c'e^6$.
Dividing the residual standard deviation by $\chi$ gives
$w_{\rm fix}\asymp e^2$ and \eqref{eq:widths} gives $w\asymp1$.
\end{proof}

\section{At what size is the transition visible?}\label{sec:data}

For a concrete test we set $e=0.08$ and $b=0.00016$, keeping
$r=0.68$. The distinction between $n$ and $N=4n$ matters here.
With the widths defined in \eqref{eq:widths}, the predicted Bernoulli curve is
\begin{equation}\label{eq:curve}
   \Phi\!\left(\frac{(p-\ps)\sqrt N}{2w}\right).
\end{equation}
The standard deviation on the probability axis is $2w/\sqrt N$.
The fixed-count analogue uses $k/n$ in place of $p$ and
$w_{\rm fix}^2=w^2-\ps(1-\ps)$. We estimate the center from the
covering tree and compare this prediction with BP on finite graphs.

For these fields Proposition~\ref{prop:certificate} certifies on
every lift that the positive solution uniquely minimizes $F_B$,
the negative solution loses more than $0.000256$ per vertex and
both spectral radii are below $0.48$. On the base we obtain numerical
radii $0.47105$ and $0.47147$ and per-vertex values $-1.253894$ and
$-1.253584$, in positive, negative order. The small-field hypotheses
for the asymptotic selection laws remain qualitative. We have not
certified them at these fields or screened individual lifts for
(G1)--(G3).

\subsection{Tree and finite-graph calculations}
We propagated all twelve distributions by convolution, mixing the
two orders in \eqref{eq:seed}. For $\Uinit$ we discretized the initial
distribution with cdf $(1+\tanh x)/2$ on a grid truncated at $\pm14$.
After the first update we split each image mass linearly between
adjacent grid points in $[-1,1]$ of spacing $1/M$. We used FFT
convolutions, clipped negative roundoff and renormalized. Solving
$l(y_t-\zs)=0$ by a secant iteration at $t=12,24,36,48,60$ gave
\[
 \widehat p_\star(\Zinit)=0.4281356032,\qquad
 \widehat p_\star(\Uinit)=0.3146164618
 \qquad (M=16\,384,\ t=60).
\]
Halving $M$ changed either value by less than $2.1\times10^{-9}$.
This is a check on discretization only.

At each size we froze four sampled lifts, using identity matchings on
the edges at $A$ and independent uniform permutations on $BC,BD,CD$,
resampling disconnected lifts. Relabeling along the star at $A$ gives
this representation of a uniform lift conditioned on connectivity.
We randomized the messages and marks as specified by the design on
each frozen graph, with equal numbers of trials across the four graphs.
We used SplitMix64 with master seed $202612260991$. The main sweeps
used single precision for messages. In a double-precision repetition
of $9\,984$ trials the counts agreed in all seven comparison cells.
The detailed fixed-count experiments for $\Zinit$ used double precision.

We stored $m=\tanh x$. At times $9,17,\ldots,161$ we tested whether
all messages satisfied $m>0.45$ or all satisfied $m<-0.45$.
These boxes are invariant and contractive in half log odds. Indeed, with
$u=2\arct(0.45)-0.08016$, we have $r\tanh u>0.483$ and
$2f'(u)<0.878$.

All $2\,304\,512$ Monte Carlo trials entered a certifying box by
time 97. This total excludes precision checks and the enumeration below.

\begin{figure}[tbp]
\centering
\input{figures}
\caption{Fraction reaching the positive solution, pooled over four
lifts per size. Labels give $N$. In (a) and (b) the dashed line is
the tree center and the curves use \eqref{eq:curve}. In (c) the two
largest $\Uinit$ samples are held out of the width fit. In (d) each
point represents a different size selected to make $n\widehat p_\star$
near an integer. The dark curves in (c) and (d) are the standard normal
cdf. Both horizontal axes are standardized. The scale factors used
to standardize them, $w$ in (c) and $w_{\rm fix}$ in (d), differ by
orders of magnitude.}
\label{fig:scales}
\end{figure}

\subsection{Two very different widths}
For $\Zinit$ the Bernoulli curves use $8\,192$ trials per probability
at $N\le1\,024$ and $4\,096$ at $N\ge2\,048$. As a reference we
retain only the contribution of the count and use
$\sqrt{\widehat p_\star(1-\widehat p_\star)}=0.49481$ in place of $w$.
For $\Uinit$ we fit \eqref{eq:curve} by binomial maximum likelihood at
the tree center on the five powers of two from $16\,384$ to $262\,144$
vertices. This gives $w=88.01$ (standard error $0.84$). Figure~\ref{fig:scales}
compares the two scales. The errors reported here are conditional
binomial model estimates. They omit graph-to-graph variation, finite-size
bias and numerical error in the tree center.

To estimate the exponent separately, we fit both center and width at
each size. We regressed the log of the resulting width in $p$ against
$\log N$ with inverse delta-method variance weights. Writing the slope
as $-\alpha$, we obtain
\[
\begin{array}{c|r@{\ \text{to}\ }l|c}
 &\multicolumn{2}{c|}{N\text{ range (powers of two)}}&
 \widehat\alpha\ \text{(standard error)}\\ \hline
 \Zinit& 256 &16\,384 &0.4969\ (0.0020)\\
 \Uinit&16\,384 &1\,048\,576 &0.4993\ (0.0069)\\
 \Uinit&65\,536 &1\,048\,576 &0.4840\ (0.0097)
\end{array}
\]
The last line illustrates sensitivity to the lower cutoff.

For $\Zinit$ the maximum absolute error at nine sampled probabilities
was $0.065,0.025,0.013$ at $N=64,128,256$, respectively.
Intermediate sizes expose a lattice effect. At the nominal center the
positive fractions for $N=196,200,552,556$ were $0.555,0.484,0.468,0.500$
from $65\,536$ trials each. The location of $n\widehat p_\star$ between
integers matters at these sizes.

\begin{table}[tbp]
\centering
\caption{Uniform random initialization with independent marks. Fractions
at the two endpoints and the nominal center, trials per probability,
and largest absolute discrepancy from the common curve over nine
probabilities. The five rows from $16\,384$ to $262\,144$ calibrate the
width. The last two rows are held out of calibration. The exponent fit
starting at $16\,384$ uses the last seven rows.}
\label{tab:uniform}
\small
\begin{tabular}{rrrrrr}
\toprule
$N$ & Trials & $p=0$ & $p\simeq\widehat p_\star$ & $p=1$ & Max.\ error\\
\midrule
$4\,096$      & $4\,096$ & .444 & .503 & .589 & .018\\
\midrule
$16\,384$     & $3\,072$ & .413 & .514 & .686 & .014\\
$32\,768$     & $2\,560$ & .379 & .502 & .750 & .015\\
$65\,536$     & $2\,048$ & .315 & .505 & .845 & .024\\
$131\,072$    & $1\,536$ & .259 & .494 & .917 & .019\\
$262\,144$    & $1\,280$ & .168 & .480 & .984 & .022\\
\midrule
$524\,288$    & $896$    & .107 & .490 & .998 & .028\\
$1\,048\,576$ & $640$    & .033 & .530 & 1.000 & .030\\
\bottomrule
\end{tabular}
\end{table}

For $\Uinit$ even a good fit can be misleading at moderate sizes.
At $N=4\,096$ the entire range of $p$ covers little more than the
linear part of the curve (Table~\ref{tab:uniform}). To see a range
from $q$ to $1-q$ for $0<q<1/2$, the constraint $p\ge0$ alone
requires, under the normal approximation,
\[
 N\ \gtrsim\
 \left(2w\,\Phi^{-1}(1-q)/\widehat p_\star\right)^2 .
\]
At $q=0.1$ this is about $514\,000$ vertices. At $p=0$ we observed
$96/896$ successes at $524\,288$ vertices and $21/640$ at $1\,048\,576$.
Over the 18 held-out points the maximum discrepancy was $0.0297$.
Refitting both parameters on these points gives a center of $0.3139$
(standard error $0.0029$).

\subsection{Moving one early update}
For $\Zinit$ we examined the two integers bracketing $n\widehat p_\star$
for every $1\le n\le256$, with $1\,024$ trials per count and size.
Among $524\,288$ fixed-count trials just
one disagreed with the prediction $\one\{k>n\widehat p_\star\}$.
It led to the following small example.

Take $n=14$, label each fiber from $0$ to $13$, and retain the identity
matchings at $A$. For $XY=BC,BD,CD$, join vertex $i$ of type $X$
to vertex $\pi_{XY}(i)$ of type $Y$. The image lists in increasing
order of $i$ are
\[
\begin{aligned}
 \pi_{BC}&=(7,9,11,6,4,1,3,10,12,0,8,13,5,2),\\
 \pi_{BD}&=(7,4,12,6,9,3,11,13,0,2,5,10,8,1),\\
 \pi_{CD}&=(5,12,1,0,9,4,11,10,13,2,6,3,8,7).
\end{aligned}
\]
Enumerating all $2^{14}$ assignments in double precision gave negative
outcomes for $k\le5$ and positive outcomes for $k\ge7$. Among the
$3\,003$ six-subsets, $2\,995$ gave the positive outcome and eight
the negative one. For example, the choices
\[
 \{0,3,6,7,8,10\}\quad\text{and}\quad\{1,3,6,7,8,10\}
\]
gave positive and negative outcomes, respectively. Separate computations
in magnetizations and half log odds agreed on the total positive count.

To resolve the effect of the locations we selected 23 sizes from
$1\,308$ to $17\,060$ vertices with $n\widehat p_\star$ close to an
integer. Using the nearest $k$ and $1\,024$ trials per size gave, for
example, $363$ successes at $(N,k)=(1\,308,140)$ and $509$ at
$(11\,800,1\,263)$. Fitting the widths jointly at the tree center gave
$w_{\rm fix}=(5.66\pm0.07)\times10^{-5}$, with one standard error.
Panel (d) of Figure~\ref{fig:scales} pools these selected sizes.
The scale is so small that varying $k$ by one on a single graph will
typically skip the observable transition.

For $\Uinit$ the count contribution is small relative to the total.
At $N=16\,384$, $131\,072$ and $524\,288$ the fixed-count design
used $2\,048$, $1\,024$ and $768$ trials per count, respectively.
Pooling these sizes at the tree center gave $90.08\pm1.14$ for the Bernoulli design
and $89.56\pm1.31$ for fixed counts. The predicted difference at $w=88$
is about $0.0012$, well below our resolution.

\section{Discussion}
An initial order can systematically select an inferior solution even
when that solution is strongly attracting and many random restarts
agree. In this example an inexpensive diagnostic is to retain the
initial sample and change the first batch. The comparison is particularly
informative because fully parallel BP also favors the better solution.
The construction gives no universal ranking of schedules.

The widths $88.01$, $0.49481$ and $5.66\times10^{-5}$ reflect three
different sources of variation. Random initial messages already vary
at zero field. Neutral messages leave the random count as the leading
source, and fixing that count reveals the much weaker effect of
\emph{where} fresh information enters the graph.
Corollary~\ref{cor:widths} explains the hierarchy for small fields.
The corresponding powers of $e$ do not specify the prefactors or the
field range in which the estimates are accurate. Computing the leading
constants would allow a direct comparison with the measured curves.
Another question is how the center moves on graph sequences with more
short cycles, where the overlap estimate at logarithmic times can fail.

\clearpage
\appendix
\section{Certifying the target of the numerical experiment}\label{sec:certificate}

The following result identifies the optimum for the fields used in
Section~\ref{sec:data}. It requires no asymptotic assumptions on the
graph. All terminating decimals in this appendix denote exact rationals.

\begin{prop}\label{prop:certificate}
On any finite lift of $K_4$, take $r=0.68$, $e=0.08$ and
$0<b\le0.00016$. The boxes $\tanh x\ge0.45$ and $\tanh x\le-0.45$
coordinatewise are invariant under $T$. Each contains a unique fixed
point $z_+$ or $z_-$, respectively, attracting its entire box.
The two spectral radii are less than $0.48$. The beliefs of $z_+$
uniquely minimize $F_B$ and $F_B(z_-)-F_B(z_+)>1.6bN$.
\end{prop}

\begin{proof}
\emph{Excluding small magnetizations.}
It suffices to locate the global minimizer on the base by
Lemma~\ref{lem:sort}. In the two-spin law defining $H(s,t)$, let
$a,d$ be the hyperbolic tangents of the two edge fields. Inverting
the covariance matrix gives
\[
 -H_{12}(s,t)=\frac r{1-r^2}\frac{1+rad}{1-rad}
             \ge\frac r{(1+r)^2}>0.24 .
\]
Indeed the covariance is $r(1-a^2)(1-d^2)/(1+rad)^2$, and the
variances are $(1-a^2)(1-r^2d^2)/(1+rad)^2$ and the expression
obtained by exchanging $a,d$.
Integrating on the square between $s$ and $t$ yields
$H(s,t)\ge (H(s,s)+H(t,t))/2+0.12(s-t)^2$.
Let $\phi(s)$ be the homogeneous zero-field objective per vertex,
$\tfrac32 H(s,s)+2\mathcal H((1+s)/2)$, using binary entropy.
On the base,
\begin{equation}\label{eq:certBound}
 F_B\ge\sum_i\phi(s_i)+0.12\sum_{i<j}(s_i-s_j)^2
          -e(s_A-s_B)-b\sum_i s_i.
\end{equation}

With $u$ the homogeneous message magnetization, the calculation in
Section~\ref{sec:geom} gives
\[
 s(u)=\frac{(1+r)u}{r+u^2},\qquad
 -\phi'(s(u))=2\arct u-\arct(u/r).
\]
Here $s(u)$ increases for $0\le u<r$ and $\phi$ is even, decreasing
on $[0,s_0]$ and increasing beyond $s_0=s(0.6)=63/65$.
On $0.4\le u\le0.5$ the last displayed difference has its minimum at
an endpoint, since its derivative has the sign of
$2r^2-r+(r-2)u^2$. Its endpoint hyperbolic tangents are $50/293$
and $11/70$, both greater than $0.15$. As $s(0.4)=0.8$ and
$s(0.5)=28/31$, integrating over $[0.82,0.90]$ gives
\[
 |s|\le0.82\quad\Longrightarrow\quad
 \phi(s)-\phi(s_0)>0.012.
\]
On the other hand $\sum_{i<j}(s_i-s_j)^2\ge2(s_A-s_B)^2$ by
minimizing over the two remaining magnetizations. Compare
\eqref{eq:certBound} with the trial value at $s_i=s_0$ and complete
the square. At any minimizer,
\[
 \sum_i(\phi(s_i)-\phi(s_0))\le e^2/(4\cdot0.24)+4b<0.008 .
\]
Thus all $|s_i|>0.82$. A pair of opposite signs would cost more than
$0.12(1.64)^2>2e+4b$. If all signs were negative, spin reversal and
interchange of $A,B$ on the base would strictly improve the field term.
Hence every $s_i>0.82$.

\emph{Trapping the optimizer.}
At this stationary point, $m_{i\to j}=\tanh x_{i\to j}$ satisfies
\[
 m_{i\to j}=r\tanh(\arct s_i-x_{j\to i})
      >r\frac{0.82-r}{1-0.82r}>0.2.
\]
The smallest half log odds $y$ satisfies
$y\ge f(2y-\arct 0.081)$. On $[\arct 0.2,\arct 0.45]$ the right side
is concave with output hyperbolic tangents exceeding $0.213$ and
$0.483$ at the endpoints, respectively, by the addition formula.
It therefore exceeds $y$ throughout that interval. The optimizer lies
in the positive box. Both boxes are invariant, and on either box the
absolute row sums of $DT$ are at most
$2(r^2-0.483^2)/(r(1-0.483^2))<0.9$.
Contraction gives uniqueness in each box. Both points lift from the
base. Every site magnetization on the negative branch is at most
$-\tanh(3\arct 0.45-\arct 0.081)<-0.8$. Reversing spins and
interchanging $A,B$ on that base belief, then pulling back, improves
its value by more than $1.6bN$. This comparison does not require
an automorphism of the lift.

\emph{A sharper derivative bound.}
For the negative point reverse spins and exchange $A,B$ on the base,
which replaces $b$ by $-b$. For either sign, the field tangents at
$A,B,C,D$ are bounded below by $(79,-81,-1,-1)/1000$, using
$\tanh v\ge v-v^3/3$ for $v\ge0$. Use the seven directed types in
the table and identify those obtained by exchanging $C,D$.
In column $i$, $j,k$ are the two input columns and $\tau_i$ is the
lower bound at the tail.
\[
\begin{array}{c|rrrrrrr}
 i&1&2&3&4&5&6&7\\
 \text{type}&AB&AC&BA&BC&CA&CB&CD\\\hline
 (j,k)&(5,5)&(3,5)&(6,6)&(1,6)&(4,7)&(2,7)&(2,4)\\
 1000\tau_i&79&79&-81&-81&-1&-1&-1\\
 1000q_i&609&607&587&589&596&601&598\\
 w_i&93&96&106&103&104&96&100
\end{array}
\]
Direct substitution gives the following rational inequalities in
every column.
\[
 r\frac{q_j+q_k+\tau_i(1+q_jq_k)}{1+q_jq_k+\tau_i(q_j+q_k)}>q_i,
 \qquad
 \frac{r^2-q_i^2}{r(1-q_i^2)}\frac{w_j+w_k}{w_i}<0.48 .
\]
By the first, iteration in magnetizations from $q$ increases to the
positive point in the box. Thus its entries exceed $q_i$. For
$m=r\tanh v$, $f'(v)=(r^2-m^2)/(r(1-m^2))$ decreases with $m>0$.
The second inequality bounds the operator norm on half log odds with
vector norm $\max_i |x_i|/w_i$. Pull back the weights by directed type,
undoing the exchange for the negative branch. The bound holds on the
whole lift.
\end{proof}

\clearpage
\newcommand{\preprint}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\journaldoi}[2]{\href{https://doi.org/#1}{#2}}

\end{document}